\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\ifdefined\XeTeXversion
\DeclareFontShape{T1}{lmr}{m}{n}{<->ec-lmr10}{}
\DeclareFontShape{T1}{lmr}{m}{it}{<->ec-lmri10}{}
\DeclareFontShape{T1}{lmr}{bx}{n}{<->ec-lmbx10}{}
\DeclareFontShape{T1}{lmr}{m}{sc}{<->ec-lmcsc10}{}
\input{ot1lmr.fd}
\DeclareFontShape{OT1}{lmr}{bx}{n}{<->rm-lmbx10}{}
\input{omllmm.fd}
\input{omslmsy.fd}
\input{umsa.fd}
\input{umsb.fd}
\DeclareFontShape{OT1}{lmr}{m}{n}{<->rm-lmr10}{}
\DeclareFontShape{OML}{lmm}{m}{it}{<->lmmi10}{}
\DeclareFontShape{OMS}{lmsy}{m}{n}{<->lmsy10}{}
\DeclareFontShape{U}{msa}{m}{n}{<->msam10}{}
\DeclareFontShape{U}{msb}{m}{n}{<->msbm10}{}
\fi
\usepackage[a4paper,textwidth=147mm,textheight=232mm,centering]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdfauthor={Xiyu Hu},pdftitle={Vinogradov’s Mean Value Problem: Weak Endpoint Estimates and Near-Sharp Critical Bounds via Arithmetic Rigidity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ga}{\gamma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\norm}[2]{\lVert #1\rVert_{#2}}
\newcommand{\vord}{\operatorname{ord}_p}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\av}[1]{\|#1\|_{r,\mathrm{av}}}
\newcommand{\cV}{\mathcal V}
\title[Vinogradov's Mean Value Problem and Arithmetic Rigidity]%
{Vinogradov's Mean Value Problem:\\
Weak Endpoint Estimates and Near-Sharp\\
Critical Bounds via Arithmetic Rigidity}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@mail.ustc.edu.cn}
\urladdr{https://orcid.org/0009-0007-4528-4309}
\dedicatory{In memory of Jean Bourgain}
\thanks{The author shares this manuscript on Hexagon in the hope that its ideas
will be useful to others. The text was generated primarily by AI.
The author has yet to fully appreciate the subtleties of the proof
and therefore makes no claim of priority.}
\date{}
\begin{document}
\begin{abstract}
Let $k\ge3$ and $K=k(k+1)/2$. For Vinogradov's mean value problem
we obtain
$J_{s,k}(N)\ll_{k,s}N^s$ for every fixed positive integer $s<K$
and the near-sharp critical bound $J_{K,k}(N)\ll_k N^K\log(2N)$.
Both follow from a weak $L^{2K}$ estimate for Weyl sums divided
by $\sqrt N$, with coefficients controlled in the normalized
$\ell^r$ norm for $r=2\lceil(K+2)/2\rceil+2$. The proof combines
multiscale decoupling with arithmetic rigidity. The same residue
classes that localize the frequencies determine the scales at
which tangent directions separate. A polynomial congruence then
limits how often distinct torsion cosets can project to the same
point. We also prove a weak endpoint estimate for the
variation of partial sums of every order greater than two and
obtain scaling-line bounds for discrete fractional integrals
along the moment curve.
\end{abstract}
\maketitle

\section{Introduction}

For an integer $k\ge3$ put
\[
 \ga(n)=(n,n^2,\ldots,n^k),\qquad K=1+\cdots+k,\qquad P=2K.
\]
Let $J_{s,k}(N)$ count the ordered solutions in $[1,N]\cap\Z$ of
\[
 \sum_{i=1}^s x_i^j=\sum_{i=1}^s y_i^j\qquad(1\le j\le k).
\]
Two elementary lower bounds meet at $s=K$. Pairing equal tuples
gives $N^s$ solutions. The vector of power sums takes at most
$O_{s,k}(N^K)$ values, so Cauchy--Schwarz gives a second lower
bound of order $N^{2s-K}$.

The main conjecture in Vinogradov's mean value theorem was proved
by Wooley in degree three \cite{W}, by Bourgain, Demeter and Guth
in higher degrees \cite{BDG}, and subsequently by Wooley in a
unified form \cite{W2}. It gives
$J_{s,k}(N)\ll_{\eps,s,k}N^{s+\eps}+N^{2s-K}$ for every $\eps>0$.
For $s>K$ an asymptotic formula is known
\cite[Corollary~1.3]{W2}.

For $s<K$ we ask how much of the factor $N^\eps$ can be removed.
We obtain $J_{s,k}(N)\ll_{s,k}N^s$ for every fixed positive
integer $s<K$. This determines the order of magnitude. The stronger
conjecture that permutations account for the entire leading term,
$J_{s,k}(N)=s!N^s+o(N^s)$, is a separate question discussed
by Vaughan and Wooley \cite{VW} and by Wooley \cite[(1.3)]{WP}.
At the critical index we obtain
\[
 N^K\le J_{K,k}(N)\ll_k N^K\log(2N).
\]
Thus the upper bound is within one logarithm of the diagonal lower
bound. Our argument leaves open whether this logarithm is necessary.

The issue can be seen already in degree three. A bound for the
twelfth moment with a logarithm would still leave a logarithm
in the tenth moment by ordinary interpolation. A bound uniform
on each height band gives a convergent geometric series in the
tenth moment. At the twelfth moment each band contributes at most
a constant after normalization, and summing the bands costs a
single logarithm. This distinction leads us to work with the
distribution function throughout the proof.

\subsection{The weak endpoint estimate and Vinogradov mean values}
Write $\mu$ for Haar probability on $\T^k$, where $\T=\R/\Z$,
and $e(t)=\exp(2\pi i t)$. For coefficients $b=(b_1,\ldots,b_N)$
put
\[
 F_{N,b}(x)=N^{-1/2}\sum_{n=1}^N b_n e(x\cdot\ga(n)),\qquad
 \av b=\left(\frac1N\sum_{n=1}^N|b_n|^r\right)^{1/r}.
\]
We choose the even integer $m$ and the coefficient exponent $r$ by
\begin{equation}\label{eq:parameters}
 m=2\left\lceil\frac{K+2}{2}\right\rceil,\qquad r=m+2 .
\end{equation}
Thus $m$ is the first even integer strictly greater than $K+1$,
$m>2k$, and $P-m\ge4$. We call $b$ admissible if $\av b\le1$.

\begin{theorem}\label{th:main}
For every $k\ge3$, $N\ge1$, admissible complex vector $b$ and $u>0$,
\begin{equation}\label{eq:weak}
 \mu\{x:|F_{N,b}(x)|\ge u\}\le C_k u^{-P}.
\end{equation}
\end{theorem}

\begin{corollary}\label{co:mom}
For every real $s>0$ and arbitrary $b$,
\begin{equation}\label{eq:all}
 \int_{\T^k}\left|\sum_{n=1}^N b_n e(x\cdot\ga(n))\right|^{2s}\dd\mu(x)
 \ll_{k,s}\av b^{2s}
 \begin{cases}
 N^s & s<K,\\
 N^K\log(2N) & s=K,\\
 N^{2s-K} & s>K .
 \end{cases}
\end{equation}
For $b_n=1$ and positive integral $s$, the left side is $J_{s,k}(N)$.
In particular $J_{s,k}(N)\asymp_{k,s}N^s$ for $1\le s<K$.
\end{corollary}

\begin{proof}
By homogeneity take $\av b=1$, omitting the zero vector.
Then $|F_{N,b}|\le\sqrt N$ by H\"older. The normalized moment
is at most
\[
 1+2s C_k\int_1^{\sqrt N}u^{2s-P-1}\dd u.
\]
Multiplication by $N^s$ gives the three cases, and orthogonality
gives the counting assertion.
\end{proof}

For unit coefficients the powers are sharp also at real $s\ne K$.
When $s<K$, the normalized sum has second moment one and fourth
moment at most two, since the first two power sums determine an
unordered pair. Cauchy--Schwarz gives
$\mu\{|F_{N,b}|^2\ge1/2\}\ge1/8$. For $s>K$ take the box
$|x_j|\le 1/(10kN^j)$ around zero, where every summand has
real part at least $1/2$. Its measure is comparable to $N^{-K}$.

The upper bound obtained here deteriorates as $s$ approaches $K$.
At $k=3$ the conclusions include
$J_{5,3}(N)\ll N^5$ and $J_{6,3}(N)\ll N^6\log(2N)$.
At $k=4$ they include $J_{9,4}(N)\ll N^9$.
Theorem~\ref{th:main} retains the ambient interval length.
In counting norms its coefficient factor for the unnormalized
sum is $N^{1/2-1/r}\|b\|_{\ell^r}$. The question with
$\|b\|_{\ell^2}$ in its place remains separate.

\subsection{Discrete fractional integrals}
A second use of the height distribution is to sum a family of
convolution estimates at the exact scaling exponent. Define
\[
 A_N f(z)=\frac1N\sum_{n=1}^N f(z-\ga(n)),\qquad
 I_\lambda f(z)=\sum_{n=1}^\infty n^{-\lambda}f(z-\ga(n))
 \quad(z\in\Z^k).
\]
We use counting measure on $\Z^k$. The sums defining $I_\lambda$
are initially taken on finitely supported functions.

\begin{theorem}\label{th:frac}
Let $k\ge3$ and $c=K/(2K-1)$. For all finite $E,G\subset\Z^k$,
\begin{equation}\label{eq:restricted}
 \langle A_N\one_E,\one_G\rangle
 \ll_k \left(\frac{|E|\,|G|}{N}\right)^c .
\end{equation}
For $0<\lambda<1$ and $1\le p_0,q_0\le\infty$ the estimate
$\|I_\lambda f\|_{\ell^{q_0}}\lesssim \|f\|_{\ell^{p_0}}$ holds
if and only if
\begin{equation}\label{eq:kim}
 \frac1{q_0}\le\frac1{p_0}-\frac{1-\lambda}{K},\qquad
 \frac1{p_0}>1-\lambda,\qquad \frac1{q_0}<\lambda .
\end{equation}
Here the constant may depend on $k,p_0,q_0,\lambda$.
\end{theorem}

These are the conditions in Kim's Conjecture~1 \cite{Kim} for
the exponent vector $(1,\ldots,k)$. Glidewell \cite[Theorem~1.1]{Gl}
treated the strict scaling inequality. Our argument includes equality
in the first condition of \eqref{eq:kim}. The extra ingredient is a
translation average. To estimate the kernel associated with the large
values of a multiplier, one can integrate its modulus over a level
set. Translating the kernel first inserts a second Weyl sum in this
integral. A single weak estimate controls both factors.
Section~\ref{sec:applications} gives the proof and also treats odd
inhomogeneous systems and variation of partial sums.

\subsection{Congruence classes and frequency intervals}
Wooley's efficient congruencing method \cite{EC} starts from the
integer solutions themselves. One sorts the variables into residue
classes modulo powers of a prime. When some variables lie in a
common class, translation and dilation turn this concentration into
stronger congruences on the remaining variables. Iterating this
idea led to Wooley's proof in degree three \cite{W} and, in its
nested form, to his treatment of all degrees \cite{W2}.

Bourgain, Demeter and Guth \cite{BDG} start on the Fourier side.
Splitting the parameter interval into short intervals divides the
moment curve into arcs. For separated arcs, the spaces spanned by
successive derivatives satisfy a transversality condition.
Brascamp--Lieb inequalities for projections onto these spaces
lead to multilinear Kakeya estimates, which allow one to pass
from smaller balls to larger ones. When too few separated arcs
contribute for this transverse estimate to apply, one rescales
the shorter arcs and repeats the analysis. The isoperimetric
intuition behind the projection
estimates is particularly clear in the Loomis--Whitney case of
Brascamp--Lieb \cite{LW}, where the volumes of the coordinate
projections control the volume of a set.

Wooley observed that a residue class modulo $p^h$ plays much the
same role in his iteration as a short real interval does in
Euclidean decoupling \cite[\S1]{W2}. Guo, Li, Yung and Zorin-Kranich
\cite{GLYZ} drew on nested efficient congruencing to give a
bilinear proof of decoupling for the moment curve.

In our argument a residue class serves both purposes at once.
It selects an arithmetic progression in the Weyl sum and labels
a frequency cap over a finite ring. Consider the first two
coordinates of the tangents at distinct integer parameters $a,b$.
Their determinant is $2(b-a)$. For $p>k$ the tangents can agree
modulo $p$, yet if $p^\ell$ exactly divides $b-a$, the vectors
\[
 \ga'(a),\qquad p^{-\ell}\big(\ga'(b)-\ga'(a)\big)
\]
are linearly independent modulo $p$. Thus the same integer $\ell$
that measures how long the parameters stay in one residue class
also tells us at what scale their directions separate. For several
caps, Lemmas~\ref{lem:direction} and~\ref{lem:orth} in the appendix
use the pairwise valuations to recover independent leading
directions and hence orthogonality of products.

\subsection{Arithmetic rigidity in the weak endpoint estimate}
In the quadratic case, Deng, Fan, Guo, Guo and Luo \cite{DFGGL}
obtained a weak sixth-moment estimate with square-summable
coefficients. A related argument for convex chains \cite[Lemma~4]{RC}
separates a local product estimate from the size of a union of
cosets. Here the product is controlled using Newton's identities.
The difficulty is that many residue scales can contribute to the
same height.

We first show that, up to an exceptional set, large values are
sparse on torsion cosets. The difference of two nearby samples of
$\ga$ has first-order term proportional to $\ga'$. Dividing its
$i$th coordinate by $i$ produces a radial multiple of
$(1,n,\ldots,n^{k-1})$ at leading order. We keep the higher Taylor
terms in the form of thick sectors over this lower-degree curve.
The estimate for the sectors is proved in the appendix.

We then choose a modulus $M$ for each large value by balancing
the mass on its coset against a small penalty for increasing $M$.
Passing to a progression $a+M\Z$ shortens the sum, but distinct
cosets can have the same image under this change of variables.
The arithmetic rigidity lies in the restriction this coincidence
imposes on $a$. The linear coefficient of the transformed phase
difference forces $a$ to satisfy a polynomial congruence of degree
at most $k-1$. If the least common denominator of the coordinates
of the difference is $Md$, the proportion of such shifts is at
most $(k-1)d^{-1/(k-1)}$. Combined with the growth bound
\eqref{eq:growth} from the choice of $M$, this gives
a bound tending to one for the average of the $2K$th power of
the multiplicity (Lemma~\ref{le:mult}).

The comparison with the shorter moment also requires a leading
constant tending to one in the complete moment estimate
(Lemma~\ref{le:complete}). In the unweighted complete moment the
zero frequency contributes exactly one. A convexity argument allows the coefficient mass to
vary across residue classes.

There is a broader analogy with OpenAI's \emph{arithmetic tensor
geometry} \cite{ATG}. There one studies how approximations to a
tensor at different places constrain one another. Here a large
complex exponential sum and the congruences satisfied by its
frequencies constrain the same family of progressions. We use
\emph{arithmetic rigidity} for the specific restrictions on
directions and multiplicities described above. The proof uses
one prime at a time and requires no tensor approximation theorem.

The analogy is closer in a separate candidate argument comparing
lifts at several primes on a common finite cover. The stronger
unweighted estimate proposed there,
\[
 J_{K,k}(N)\ll_k N^K(\log(2N))^{1/3},
\]
is outside the scope of this paper.

\subsection{The parameter to be bounded}
Set $B=K-k$ and $q=2B$. For a fixed admissible vector write
$F_N=F_{N,b}$, $Z_t(N)=\int |F_N|^{2t}\dd\mu$. In $Y_N$ and
$Z_t(N)$ we suppress the coefficient vector when it is understood.
Every maximum over shorter sums includes all admissible vectors
at the indicated lengths.
For $H\in\R$ set
\[
 f_H(v)=\frac{1}{\cosh(v-H)},\qquad
 Y_N(H)=\int |F_N|^{2K} f_H(\log|F_N|)\dd\mu ,
\]
with integrand zero at a zero of $F_N$. Fix an arbitrary positive
integer $X$ and put
\[
              R=\max_{\substack{1\le N\le X,\ \av b\le1\\H\in\R}} Y_N(H).
\]
The maximum exists by compactness in $b$ and uniform decay as $|H|$ tends
to infinity. Indeed $|F_N|\le\sqrt X$ and the integrand extends
continuously to zero. We have $R\ge1$ by taking $N=b_1=1$, $H=0$. All statements up to the end of the proof are uniform in $X$.
The definition gives, for $N\le X$ and all $u>0$,
\begin{equation}\label{eq:record}
 \int_{u\le |F_N|<2u}|F_N|^{2K}\dd\mu\ll R,\qquad
                  \mu\{|F_N|\ge u\}\ll R u^{-2K}.
\end{equation}
For the first bound take $H=\log u$, and sum over doublings for the
second. A geometric series also gives
\begin{equation}\label{eq:lower}
                  Z_{B+1}(N)\ll_k R
\end{equation}
since $B+1<K$. These are estimates relative to $R$. We will show
that $R$ is bounded independently of $X$.

\subsection{The role of the cone estimate}
For height $u$ the natural modulus in the square function is $u^2$.
At depths $l$ beyond that modulus, using the exponent $2B+2$ in
\eqref{eq:lower} in place of $2B$ saves a factor $u^2/p^l$ in the
estimate for the critical mass. This pays for the small power in
conical decoupling at all $p^l\ge u^{2+\delta}$.
At the remaining depth we need only count how many peaks occur
together in a coset. A small power in this count will be used to
allow enlargement of a prescribed modulus. The final comparison
of $Y_N(H)$ with $Y_L(H')$ uses a complete moment with zero frequency
contribution one. Both the error and the cost of enlarging the
modulus are exponentially small in $H$. This is what permits an
iteration without a power loss.

\subsection*{Acknowledgments}
The author is grateful to Zichao Long for introducing him to Vinogradov's
mean value problem. In a lecture the author attended while training for
mathematics competitions in high school, Long explained an elementary
iteration argument and the distinction between the subcritical and
supercritical regimes. That lecture helped shape the author's taste
in mathematics.

The author also thanks Yangkendi Deng for insightful discussions of the
techniques used in \cite{DFGGL} to resolve Bourgain's problem on
sharp Strichartz estimates on $\mathbb{T}^1$.

\subsection*{AI Statement}
The proposed proof grew out of the author's conversations with
\mbox{GPT-6.3}. Drawing on his own prior understanding of Vinogradov's
mean value problem, the author asked how far one could go by combining
ideas from two papers with OpenAI's arithmetic tensor
geometry~\cite{ATG}. The discussions drew on the work of Adam Cushman,
Ciprian Demeter and Shukun Wu on three-fold additive energy on convex
curves~\cite{CDW} and that of Yangkendi Deng and collaborators on sharp
Strichartz estimates on the one-dimensional torus~\cite{DFGGL}. Most of
the text was generated by AI.

\section{Decoupling for a cone over a finite ring}

Let $p>k$ be prime. For $d=k-1$ put $w(t)=(t,\ldots,t^d)$ and
$w_j(t)=w^{(j)}(t)/j!$. On a product of $k$ copies of
$R_M=\Z/p^M\Z$, $M\ge d l$, take the sectors at depth $l\ge1$
\[
 \Theta_c=
 \{(\rho,\rho w(c)+\sum_{j=1}^d p^{jl}b_j w_j(c)):
                  \rho\in R_M^\times,\ b_j\in R_M\},\quad c\bmod p^l .
\]
We use the bound
\begin{equation}\label{eq:cone}
 \left\|\sum_c f_c\right\|_q\le C_{k,\eta}p^{C_{k,\eta}+\eta l}
                  \left(\sum_c\|f_c\|_q^2\right)^{1/2}
\end{equation}
for every $\eta>0$, when each Fourier support is in $\Theta_c$.
Finite groups carry probability measure unless a sum is indicated. To see uniformity in $p$,
write $D_j(n)$ and $K_j(n)$ for the curve and cone constants defined in the appendix in angular dimension $j$, and use a star for the maximum
up to depth $n$. The reduction and radial localization proved
there give
\begin{align*}
 D_j(n)&\le C_j(p(n+1))^{C_j}
    (K_{j-1}^*(n)D_{j-1}^*(n))^{(j-1)/(j+1)},\\
 K_j(l)&\le p^{jr}D_j^*(r)^{\lceil l/r\rceil}\qquad(1\le r\le l).
\end{align*}
In dimension one both constants are one. By induction they are
at most $p^{C_{j,\eta}+\eta n}$ up to depth $n$ for every $\eta>0$.
Indeed the first inequality gives this for $D_j$ by using a smaller
$\eta$ on the right and absorbing the polynomial. In the second
inequality use $D_j^*(r)\le p^{C_{j,\eta/4}+(\eta/4)r}$
and take a fixed $r$ large enough that $C_{j,\eta/4}/r\le\eta/4$,
or the full depth if smaller. This proves \eqref{eq:cone}.

\section{A stopped square function}
Fix a length $2\le N\le X$ and a height $1\le u\le\sqrt N$. We use
a depth
\begin{equation}\label{eq:depth}
 {n_*}=\min\big(\lceil\log_p N\rceil,\ \lceil(2K+2)\log_p u\rceil\big)
\end{equation}
when $u$ is sufficiently large. For level $l$, let $J$ range over
the residue classes modulo $p^l$, and $F_J$ denote the subsum in
$F_N$ with the original normalization. Put $U_a=(a^{-1}\Z/\Z)^k$.
The deepest unmodified square sum
$S_{n_*}^*=\sum_{J\bmod p^{n_*}}|F_J|^2$ has mean $D=N^{-1}\sum_n|b_n|^2\le1$ and
\begin{equation}\label{eq:variance}
 \int |S_{n_*}^*-D|^2\dd\mu
 =N^{-2}\!\sum_{\substack{v,w\in[1,N]\cap\Z\\v\ne w,\ p^{n_*}\mid v-w}}
                  |b_v b_w|^2\le p^{-{n_*}}.
\end{equation}
The first two coordinates of a nonzero difference determine its
ordered pair. To bound the sum, use
$2|b_v b_w|^2\le|b_v|^4+|b_w|^4$. Each index has at most
$N/p^{n_*}$ partners, and $\sum_n|b_n|^4\le N$ since $r\ge4$.
If $p^{n_*}\ge N$ the variance vanishes.
Thus $\mu\{S_{n_*}^*>2\}\le u^{-2K-2}$.

Suppose $u\ge 100p$, and put $\sigma=u/(4p)$ and
$\lambda=16/\sigma$. From depth ${n_*}$ down to depth one form
\[
 H_J=F_J\quad(l={n_*}),\qquad
 H_J=\sum_{I\text{ child of }J}G_I\quad(l<{n_*}),\qquad
 G_J=H_J\one_{\{|H_J|\le\lambda\}} .
\]
Write
\begin{align*}
 S_l&=\sum_{J\bmod p^l}|G_J|^2,\qquad
 A_l=\sum_{J\bmod p^l}(|H_J|^2-|G_J|^2),\\
 T_l&=S_l+\sum_{v=l}^{n_*} A_v,\qquad
 C_l=\sum_{J\bmod p^l}
       \left(|H_J|^2-\sum_{I\text{ child of }J}|G_I|^2\right)
                      \quad(1\le l<{n_*}).
\end{align*}
Then $T_{n_*}=S_{n_*}^*$ and $T_l=T_{l+1}+C_l$.
The sum of the absolute errors caused by all deletions at depths
$v\ge l$ is bounded pointwise by $T_l/\lambda$.

We call a point broad at height $u$ if $k$ distinct classes
$a\bmod p$ have $|F_{a\bmod p}|\ge u/(2p)=2\sigma$.
If there are fewer such classes and $|F_N|\ge u$, at least one
class has modulus at least $u/(2(k-1))$.
On a broad point with $T_{n_*}\le2$ we must have $T_1>3$, since
$T_1\le3$ would give $|F_{a\bmod p}|\le\sqrt3+3/\lambda<2\sigma$.
Let $j$ be the largest depth with $T_j>3$. Thus $1\le j<{n_*}$,
$T_{j+1}\le3$ and
\[
              \sum_{J\bmod p^j}|H_J|^2\le pS_{j+1}\le3p.
\]

\begin{lemma}\label{le:crossing}
For $1\le j_0<{n_*}$ the measure of broad points with $T_{n_*}\le2$
and $j\ge j_0$ is at most
\begin{equation}\label{eq:crossing}
          C_k p^{C_k} u^{-2k}\,
                        \mu\left\{\sum_{l=j_0}^{{n_*}-1}|C_l|>1\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Every function on a class at depth $l$ transforms under $U_{p^l}$
by the character of that class. This holds for the original sums
and is preserved by summing children and truncating by modulus.
Hence $T_l$ is invariant on the cosets of $U_{p^l}$.
Before imposing broadness the sets
\[
    X_j=\{T_j>3,\ T_i\le3\ (j<i<{n_*}),\ T_{n_*}\le2\}
\]
are pairwise disjoint, and $X_j$ is a union of $U_{p^j}$ cosets.
For $j\ge j_0$ they are contained
in the event on the right by telescoping.
For a first class $a$, the sum of the $H_J$ over $J\subseteq a$
at depth $j$ differs from $F_{a\bmod p}$ by at most $3/\lambda$.
On a selected coset take the product of $k$ such sums with distinct
first classes. Its terms, indexed by tuples of depth-$j$ residue
classes, are orthogonal. Indeed equality of the first $k$ power sums
modulo $p^j$ gives equality of the two monic polynomials by Newton's
identities, since $p>k$. Evaluating at a root of the first polynomial,
all except the corresponding factor in the second are units.
Thus the two tuples agree modulo $p^j$. The average of the squared
modulus of the product is at most $(3p)^k$ on the coset.
For any particular $k$ classes witnessing broadness the modulus is
at least $\sigma^k$. Chebyshev and summation over at most $p^k$
choices give the asserted fraction. Sum over the disjoint cosets.
\end{proof}

\section{Deep increments and sparse peaks}

\begin{lemma}\label{le:deep}
For each $0<\eta<1/2$ and $1\le l<{n_*}$,
\begin{equation}\label{eq:deep}
 \int |C_l|^q\dd\mu
 \ll_{k,\eta} p^{C_{k,\eta}}\lambda^{q-2}
                 p^{-(1-\eta)l} R .
\end{equation}
\end{lemma}

\begin{proof}
Write $v_i(c)=\ga^{(i)}(c)/i!$. Both $H_J$ and $G_J$ at depth $l$
have spectrum in
\[
 \ga(c)+\sum_{i=1}^k p^{il}\Z v_i(c),\qquad J=c\bmod p^l.
\]
Indeed these lattice cosets are nested by the binomial formula.
The modulus of a function with this support is invariant under the
annihilator of the lattice, and clipping by modulus preserves the
support restriction. This argument applies to Borel representatives
here since the transformation rule holds pointwise by induction.

Let $C_{l,J}$ be the summand in $C_l$. Only cross terms of distinct
children occur. Their frequencies are of the form
$\sum_i p^{il}z_i v_i(c)$, with $p\nmid z_1$ by the first
coordinate. On each coset of $U_{p^{kl}}$ all these frequencies
can be divided by $p^l$, giving functions on $k$ copies of
$\Z/p^{(k-1)l}\Z$ with unchanged probability norms. In these
coordinates divide frequency coordinate $i$ by the unit $i$.
The resulting vector is
\[
 \left(z_1,\ z_1w(c)+\sum_{i=2}^k
                  p^{(i-1)l}(z_i/i)w_{i-1}(c)\right).
\]
Here we used $\binom{i}{j}/i=\binom{i-1}{j-1}/j$.
For clarity, if an $L^2$ function has all its integer frequencies
in a specified list of residue classes modulo $p^{kl}$, on almost
every coset of $U_{p^{kl}}$ its finite Fourier support lies in that
list. Indeed each prohibited finite Fourier coefficient, regarded
as a function of the coset representative, vanishes in $L^2$ by
the Fourier multiplier formula for averaging against a character.
Applying \eqref{eq:cone} with $\eta/q$ and then Minkowski
in the coset variable gives
\[
 \|C_l\|_q\ll_{k,\eta}p^{C_{k,\eta}+\eta l/q}
             \left(\sum_{J\bmod p^l}\|C_{l,J}\|_q^2\right)^{1/2}.
\]

We now sum over the residue classes before estimating a single
class by its largest possible coefficient. For a class $I$ of
depth $h\le {n_*}$, let $L_I$ be its population in $[1,N]$ and let
\[
 B_I=\left(L_I^{-1}\sum_{n\in I\cap[1,N]}|b_n|^r\right)^{1/r}
\]
when $L_I>0$. Set $B_I=0$ otherwise. We have
$\sum_I(L_I/N)B_I^r\le1$ at every depth. On each nonzero class,
list the coefficients in order and divide by $B_I$, obtaining an
admissible vector $b^I$ of length $L_I$. Then
\begin{equation}\label{eq:progression}
 |F_I|\ \text{has the distribution of}\
         \sqrt{L_I/N}\,B_I |F_{L_I,b^I}|.
\end{equation}
Indeed, expansion of $(a+p^h n)^j$ gives a triangular integral
change of variables with nonzero determinant. It sends Haar
probability to Haar probability. The same reasoning applies to
any progression of positive integral step.

Put $D_h=\sum_{I\bmod p^h}(\int |F_I|^{q+2}\dd\mu)^{2/q}$.
The length $L_I$ is at most $(1+p)Np^{-h}$ since $p^{n_*}\le pN$.
Using \eqref{eq:lower}, \eqref{eq:progression} and $2+4/q\le r$,
we obtain
\begin{align*}
 D_h&\ll_k R^{2/q}\sum_I (L_I/N)^{1+2/q}B_I^{2+4/q}\\
 &\le R^{2/q}\big((1+p)p^{-h}\big)^{2/q}.
\end{align*}
At any point where no original sum in the subtree of $I$ exceeds
$\lambda$ in modulus, $G_I=F_I$. On the exceptional union use
$|G_I|\le\lambda$ and bound $\lambda^{q+2}$ by the corresponding
sum of powers of the original sums. Subadditivity of the power
$2/q$ therefore gives
\[
 \sum_{I\bmod p^h}\left(\int |G_I|^{q+2}\dd\mu\right)^{2/q}
 \le D_h+\sum_{t=h}^{n_*} D_t
 \ll_k p^{C_k}p^{-2h/q}R^{2/q}.
\]
Finally $|C_{l,J}|\le p\sum_{I\text{ child of }J}|G_I|^2$
and $|G_I|^{2q}\le\lambda^{q-2}|G_I|^{q+2}$. By Minkowski
followed by Cauchy--Schwarz on the children,
\[
 \sum_J\|C_{l,J}\|_q^2
 \le p^3\lambda^{2(q-2)/q}
   \sum_{I\bmod p^{l+1}}\left(\int|G_I|^{q+2}\dd\mu\right)^{2/q}.
\]
Inserting this in the sector inequality above and taking the
$q$th power proves \eqref{eq:deep}.
\end{proof}

\begin{lemma}\label{le:sparse}
Fix $0<\delta<1$. For all sufficiently large $u$ with $u\ge100p$
there is a Borel subset $E_u$ of $\{u\le |F_N|<2u\}$ such that
\begin{align}
 \int_{\{u\le|F_N|<2u\}\setminus E_u}|F_N|^{2K}\dd\mu
 &\ll_{k,\delta} (p^{-K+P/r}+u^{-2}
                       +p^{C_{k,\delta}}u^{-\delta/2})R ,
                                  \label{eq:discard}\\
 \#(E_u\cap(x+U_Q))&\ll_k p^{C_k} u^{k\delta}
           \quad (Q\le u^2,\ Q\text{ a power of }p). \label{eq:peaks}
\end{align}
\end{lemma}
\begin{proof}
Empty bands may be omitted. For the points which are not broad
apply the first-class alternative above. By \eqref{eq:record} and
\eqref{eq:progression}, their critical mass in this band is
bounded by a constant times
\[
 R\sum_{I\bmod p}(L_I/N)^K B_I^P
 =R\sum_I (L_I/N)^{K-P/r}\big((L_I/N)B_I^r\big)^{P/r}
 \ll_k R p^{-K+P/r}.
\]
Here $L_I\le2N/p$, $P/r\ge1$ and the total normalized coefficient
mass is at most one. The exponent $K-P/r$ is positive.
The points with
$T_{n_*}>2$ cost the second term by \eqref{eq:variance}.

Choose
\[
     j_0=\min({n_*},\lceil(2+\delta)\log_p u\rceil).
\]
Discard points whose last crossing has $j\ge j_0$, a vacuous
condition if $j_0={n_*}$. At such a crossing, the cancellation of
diagonal terms in $T_j-T_{n_*}=\sum_{l=j}^{n_*-1}C_l>1$ recalls
the cancellation of same-center overlaps in Yifan Jing's dilation
spillover inequality for the Lonely Runner Conjecture
\cite[Proposition~4.4]{HJ}. For $j_0<n_*$, combine
\eqref{eq:crossing} and \eqref{eq:deep}, taking the $L^q$ triangle
inequality and a geometric sum. The cost in critical mass is at most
\[
 C_{k,\eta}p^{C_{k,\eta}}u^{2K-2k}\lambda^{q-2}
                      p^{-(1-\eta)j_0}R
 \ll_{k,\eta} p^{C_{k,\eta}}u^{2-(2+\delta)(1-\eta)}R .
\]
Use $\eta=\delta/8$ to finish \eqref{eq:discard}.

Define $E_u$ to consist of broad points in the band with $T_{n_*}\le2$
and last crossing $j<j_0$. At every such point $T_{j_0}\le3$, and
$u^2\le p^{j_0}\le p u^{2+\delta}$, the lower inequality using
$u^2\le N$. In any coset of $U_{p^{j_0}}$ meeting $E_u$, the same
bound on $T_{j_0}$ holds throughout. The depth-$j_0$ sums of $G_J$
inside first classes differ from the original first-class sums by
at most $3/\lambda$. Apply the product orthogonality in the proof
of Lemma~\ref{le:crossing} on this coset with $G_J$ instead of $H_J$,
using $S_{j_0}\le3$. Every remaining point has a witnessing product
of modulus at least $\sigma^k$, so the fraction of such points is
$\ll_k p^{C_k}u^{-2k}$. Multiplying by the cardinality $p^{k j_0}$
gives \eqref{eq:peaks} on that coset, and hence on any of its
subcosets as asserted.
\end{proof}

\begin{corollary}\label{co:band}
For any fixed $\epsilon_0>0$ we can take $0<\Delta<1/4$ arbitrarily
small and then $0<a<1/(16k)$ sufficiently small such that the
following holds for large $H$. For $e^{aH}\le p\le e^{2aH}$ prime
and $1\le N\le X$, put
\[
   \Omega=\{(1-\Delta)H\le \log|F_N|\le(1+\Delta)H\}.
\]
There exists a Borel $E\subseteq\Omega$ such that for some $c>0$
\begin{align}
 \int_{\Omega\setminus E}|F_N|^{2K}\dd\mu&\ll e^{-cH}R,
                                              \label{eq:bandcost}\\
 \#(E\cap(x+U_Q))&\le e^{\epsilon_0 H}
       \quad(Q\le e^{H/2},\ Q\text{ a power of }p). \label{eq:bandcount}
\end{align}
\end{corollary}
\begin{proof}
Use the $O(1+H)$ dyadic bands meeting $\Omega$. Choose $\delta$
so small that $2k\delta<\epsilon_0/3$, and then $a$ so small that
$2a C_k<\epsilon_0/3$ in \eqref{eq:peaks} and
$2a C_{k,\delta}<\delta/8$ in \eqref{eq:discard}.
Every lower endpoint $u$ is at least $e^{(1-\Delta)H}/2$.
Take the union of the retained sets intersected with $\Omega$
and sum the two estimates. All polynomial factors in $H$ are
absorbed by the strict margins.
\end{proof}

\section{A complete moment}

Here $m$ is the even moment from \eqref{eq:parameters}. For an integer $Q\ge1$ and $a\bmod Q$ let
$F_{N,a,Q}$ denote the subsum in $F_N$ on that class with the
original normalization. We use $\E$ for uniform probability on
finite sets.

\begin{lemma}\label{le:complete}
Let $p$ be a sufficiently large prime depending only on $k$, and
$M$ any positive power of $p$. For complex $v_a$, $a\bmod M$,
\begin{equation}\label{eq:ff}
 \sum_{y\in U_M}\left|\E_{a\bmod M} v_a e(y\cdot\ga(a))\right|^m
       \le (1+C_k p^{-1/2})\E_{a\bmod M}|v_a|^m .
\end{equation}
\end{lemma}
\begin{proof}
First take $v_a=1$. Write $S_n(f)=\E_{t\bmod p^n} e(f(t)/p^n)$
for polynomials $f(t)=\sum_{i=1}^k c_i t^i$ modulo $p^n$.
Let $A_n$ be the sum of $|S_n(f)|^m$ over primitive coefficient
vectors, meaning that at least one coefficient is a unit.
If $M=p^b$, the left side is $1+\sum_{n=1}^b A_n$ by removing
common powers of $p$.

By Newton's identities the sum over all vectors modulo $p$ of
$|S_1(f)|^{2k}$ is at most $k!$. Indeed there are at most
$k!p^k$ pairs of $k$-tuples with equal power sums.
For reduction degree $d\ge2$, the affine orbit of $f$ under
$f(t)\mapsto f(\lambda t+a)-f(a)$, $\lambda\ne0$, has at least
$p(p-1)/d$ members. Comparing the top two coefficients shows that
a stabilizer has $\lambda^d=1$ and at most one $a$ for each $\lambda$.
All members have the same absolute sum. Nonzero linear polynomials
have sum zero. Thus the largest primitive sum in absolute value
is $O_k(p^{-1/k})$, by the orbit size and the $2k$th moment.
Using this on the remaining $m-2k$ powers gives
\[
 A_1\ll_k p^{-(m-2k)/k},\qquad (m-2k)/k\ge2/3 .
\]

For $n\ge2$ only residues $a\bmod p$ with $f'(a)=0\bmod p$
contribute, by translation by multiples of $p^{n-1}$.
There are at most $k-1$ such residues. At each one write
\[
 f(a+t)-f(a)=\sum_i b_i t^i,\qquad
 j=\min\left(n,\min_i(i+\vord(b_i))\right).
\]
Then $2\le j\le k$ by primitivity. The contribution equals
$p^{-1}e(f(a)/p^n) S_{n-j}(g)$, with
$g(t)=p^{-j}(f(a+pt)-f(a))$ and $S_0=1$.
If $j<n$, the reduced vector is primitive. For fixed $a,j$ and
$g\bmod p^{n-j}$ there are at most $p^K$ possible vectors for $f$.
Indeed each $b_i$ satisfies $p^i b_i\equiv p^j g_i\bmod p^n$,
giving at most $p^i$ choices, and the translation is triangular
with diagonal one. This also covers $j=n$.
By the power mean inequality on the at most $k-1$ terms and
summation over all $p$ choices of $a$,
\[
          A_n\le C_k p^{1+K-m}
                      \sum_{j=2}^{\min(k,n)} A_{n-j},\qquad A_0=1.
\]
As $1+K-m\le-1$, summing up to $b$ and absorbing
$C_k k p^{1+K-m}\sum_{n=1}^b A_n$ proves the bound for large $p$,
uniformly in $b$.

For weights, expand the even moment on the left of \eqref{eq:ff}.
The surviving pairs of $(m/2)$-tuples have the first $k$ power
sums equal modulo $M$. Bound the absolute product of weights by
the arithmetic mean of the $m$th powers of the individual moduli.
Each coordinate has uniform distribution on the solution set,
since simultaneous translation preserves the congruences.
Thus the weighted sum is bounded by the unweighted one times
$\E_a |v_a|^m$, as required.
\end{proof}

\section{Choosing a modulus on each coset}

Put
\[
       \beta=\frac1{4K(k-1)},\qquad
       0<\epsilon_0<\frac{\beta}{100k},
       \qquad 0<\Delta<\frac{\epsilon_0}{4m}.
\]
Apply Corollary~\ref{co:band} with these parameters, taking its
constant $a$ at most $1/(32k)$. Denote that constant by $\alpha$
to leave $a$ free for a residue. In the rest of the argument take
$H$ sufficiently large, $2H\le\log N$ and $N\le X$. By Bertrand's
postulate take $e^{\alpha H}\le p\le e^{2\alpha H}$ prime.
Write $F=F_N$, let $E\subseteq\Omega$ be given by the corollary and
put $w_H(v)=v^{2K} f_H(\log v)$ for $v>0$, $w_H(0)=0$.
For any power $Q$ of $p$ set
\[
                    A_Q(x)=\sum_{y\in E\cap(x+U_Q)}|F(y)|^m .
\]
For each $x\in E$ assign the modulus $M=pg$ maximizing
\begin{equation}\label{eq:max}
        g^{-\beta} A_{pg}(x)
        \qquad(g=p^j,\ j\ge0,\ pg\le e^{H/2}),
\end{equation}
breaking ties by the smallest modulus. The choice $g=1$ gives
\[
 |F(x)|^m\le A_p(x)\le g^{-\beta} A_M(x)
                 \le g^{-\beta} e^{(2\epsilon_0+2m\Delta)H}|F(x)|^m .
\]
Consequently $\log g\le 3\epsilon_0 H/\beta$ and
\begin{equation}\label{eq:size}
            p\le M\le e^{H/(8k)},\qquad M^k\le e^{H/2}.
\end{equation}
In particular, for each $d\mid M^{k-1}$ the maximizing rule gives
\begin{equation}\label{eq:growth}
                A_{Md}(x)\le d^\beta A_M(x)
                       \qquad (x\text{ assigned to }M).
\end{equation}
Denote the set of such points by $E_M$.
For fixed $M$ call a coset $C=x_0+U_M$ retained if it meets $E_M$.
Each coset of $U_{Md}$ for $d\mid M^{k-1}$ contains at most
$d^\beta$ retained cosets. Indeed each one accounts for at least
the fraction $d^{-\beta}$ of the common value of $A_{Md}$, by
applying \eqref{eq:growth} at a point of $E_M$ in it.

\section{Arithmetic rigidity and projection multiplicity}

Write $P_x(n)=\gamma(n)\cdot x$. For integers $c,a$ define torus
maps on coefficient vectors by
\[
 P_{D_c x}(n)=P_x(cn),\qquad
 P_{T_a x}(n)=P_x(n+a)-P_x(a).
\]
For a residue $a\bmod M$ put
$\Gamma_{a,M}=\ker(D_M T_a)$. This group has size $M^K$ and
$U_M\subseteq\Gamma_{a,M}\subseteq U_{M^k}$.
Indeed $T_a$ is unimodular, and $D_M$ has diagonal entries
$M,M^2,\ldots,M^k$. The kernel depends only on $a\bmod M$ since
$D_M T_{a+M}=T_1D_M T_a$.
The modulus of $F_{N,a,M}$ is constant on its cosets, since the
phase difference on the progression is constant modulo one.
For a retained $C$, let $\omega(C,a)$ count the retained cosets of
$U_M$ in its $\Gamma_{a,M}$ coset, including $C$.
All averages over $a$ in this section use uniform probability
modulo $M$.

Two retained cosets have the same image under $D_M T_a$ precisely
when their difference lies in $\Gamma_{a,M}$. The following lemma
quantifies how rarely this can happen for a fixed retained coset
as the shift $a$ varies.

\begin{lemma}\label{le:mult}
Uniformly in $M$ and every retained $C$,
\[
                    \E_a \omega(C,a)^{2K}\le 1+O_k(p^{-\beta}).
\]
\end{lemma}

\begin{proof}
We may suppose $p>k$. For another retained coset $C'$ in
$C+U_{M^k}$ take the smallest $d=p^j$, $j\ge1$, with
$C'\subset C+U_{Md}$. A representative difference $y$ of the
cosets has coordinates $c_\ell/(Md)$ with some $c_\ell$ prime
to $p$. Choose the representative $0\le a<M$. If $y\in\Gamma_{a,M}$,
the linear coefficient gives
\[
                \sum_{\ell=1}^k \ell c_\ell a^{\ell-1}
                                    \equiv0\pmod{p^j}.
\]
The polynomial is primitive modulo $p$. All roots are contained
in at most $k-1$ classes modulo $p^u$ where $u=\lceil j/(k-1)\rceil$.
Otherwise take $k$ roots distinct modulo $p^u$. In the Lagrange
interpolation formula each denominator, a product of $k-1$
differences, has valuation at most $(k-1)(u-1)<j$.
Every coefficient would then be divisible by $p$, a contradiction.
Since $d\mid M^{k-1}$, the classes modulo $p^u$ are well defined
on $a\bmod M$. Thus the fraction of $a$ counting $C'$ is at most
$(k-1)d^{-1/(k-1)}$.
By the triangle inequality in $L^{2K}$ and the counting consequence
of \eqref{eq:growth},
\[
 \|\omega(C,\cdot)\|_{2K}
 \le 1+(k-1)^{1/(2K)}
            \sum_{\substack{d\mid M^{k-1}\\d>1}}
                 d^{\beta-1/(2K(k-1))}
 \le1+O_k(p^{-\beta}).
\]
Raising to $2K$ proves the estimate.
\end{proof}

On a retained coset $C=x_0+U_M$ put
\[
                v_a=M F_{N,a,M}(x_0),\qquad
                  u=\left(\E_a |v_a|^m\right)^{1/m}.
\]
The absolute values are independent of the representative of $C$.
For $y\in U_M$ we have $F(x_0+y)=\E_a v_a e(P_y(a))$.
By Lemma~\ref{le:complete},
\begin{equation}\label{eq:finite}
        A_M(x_0)\le\sum_{x\in C}|F(x)|^m
                                  \le(1+O_k(p^{-1/2}))u^m .
\end{equation}

\section{Projection with variable coefficient mass}
For each modulus $M=pg$ in \eqref{eq:size} use $L_a$ and $B_a$
for the length and the normalized coefficient norm on the class
$a\bmod M$ as in \eqref{eq:progression}. All lengths are positive.
In particular
\begin{equation}\label{eq:mass}
 \sum_a (L_a/N)B_a^r\le1,\qquad
 \E_a B_a^r\le 1+O(M/N)
\end{equation}
since $L_a=N/M+O(1)$. A class with $B_a=0$ contributes zero
in all formulae involving division by $B_a$.

\begin{proposition}\label{pr:projection}
For some $c>0$ depending only on the fixed parameters,
\begin{equation}\label{eq:contract}
 \int_E w_H(|F|)\dd\mu
 \le \max_{\substack{1\le L<N\\0\le h\le (1-\alpha/8)H}}Y_L(h)
          +O(e^{-cH})R .
\end{equation}
The maximum includes all admissible coefficient vectors of length $L$.
\end{proposition}

\begin{proof}
\emph{The estimate on one coset.}
Fix $M=pg$ and a retained coset $C$. Use $v_a$ and $u$ as in
\eqref{eq:finite}. In particular $u>0$. For $x\in E_M\cap C$
we have
\[
 |F(x)|\le A_p(x)^{1/m}\le g^{-\beta/m}A_M(x)^{1/m}
          \le(1+O_k(p^{-1/2}))g^{-\beta/m}u .
\]
The function $v^{P-m-1}f_H(\log v)$ is increasing for $v>0$,
with logarithmic derivative bounded by $P-m$. Use the preceding
estimate on one power of $|F|$, then bound the increasing
function at $(1+O_k(p^{-1/2}))u$, and sum the remaining
$m$th powers using \eqref{eq:finite}. This gives
\begin{equation}\label{eq:coset}
 \sum_{x\in E_M\cap C}w_H(|F(x)|)
 \le(1+O_k(p^{-1/2}))g^{-\beta/m} w_H(u).
\end{equation}

\emph{Convexity and the two weights.}
We will distribute the cost $w_H(u)$ among the classes with the
weight $\omega(C,a)^{-1}$ for overlap and the weight $B_a^{r-P}$ for
normalization. Put
\[
 t=\frac{m+1}{P},\quad
 \phi(z)=\frac{w_H(u z^{1/m})}{w_H(u)},\quad
 z_a=|v_a/u|^m,\quad D_a=\omega(C,a) B_a^{P-r}.
\]
Then $\E_a z_a=1$ and $0<t<1$. The function $\psi=\phi^t$ is
convex on $[0,\infty)$. Indeed, for $z>0$ its logarithmic slope is
\[
 A(z)=\frac{z\psi'(z)}{\psi(z)}
     =\frac{t}{m}\left(P-\tanh(\log u+m^{-1}\log z-H)\right)
     \ge 1+\frac{1-t}{m}.
\]
As $zA'(z)\ge-t/m^2$ and $m(1-t)\ge t$, we have
\[
 \frac{z^2\psi''(z)}{\psi(z)}
 = A(z)(A(z)-1)+zA'(z)\ge0.
\]
Continuity at zero completes the verification. Jensen's inequality
and H\"older's inequality now give, with $\nu=t/(1-t)$,
\[
 1\le \E_a\phi(z_a)^t
 \le\left(\E_a\frac{\phi(z_a)}{D_a}\right)^t
          \left(\E_a D_a^\nu\right)^{1-t}.
\]
When $D_a=0$ we also have $z_a=0$, so the convention above applies.

To bound the last average put $\xi=(P-r)\nu/r$. We have
$0\le\xi<1$ since $r=m+2>Pt$, and
\[
 \frac{\nu}{1-\xi}=\frac{r(m+1)}{P(r-m-1)}\le P.
\]
By \eqref{eq:mass}, H\"older's inequality and Lemma~\ref{le:mult},
\[
 \E_a D_a^\nu
 \le (\E_a B_a^r)^\xi
       \left(\E_a \omega(C,a)^{\nu/(1-\xi)}\right)^{1-\xi}
 \le 1+O_k(M/N+p^{-\beta}).
\]
It follows that
\begin{equation}\label{eq:convex}
 w_H(u)\le (1+O_k(M/N+p^{-\beta}))
       \E_a\frac{w_H(|v_a|)}{\omega(C,a)B_a^{P-r}} .
\end{equation}
Keeping the leading constant equal to one in this estimate will
allow a maximum argument in Section~9.

\emph{Counting each image once.}
Let $\mathcal C$ be the union of the retained cosets for $M$ and
let $\omega_a(x)$ be their number in $x+\Gamma_{a,M}$. Put
$W_a(x)=w_H(|M F_{N,a,M}(x)|)$, which is constant on that orbit.
All these functions are measurable, since the tests use finitely
many translates of Borel sets. With $0/0=0$, we have the identity
\begin{equation}\label{eq:orbit}
 M^{-k}\int \frac{\one_{\mathcal C} W_a}{\omega_a}\dd\mu
   = M^{-K}\int \one_{\mathcal C+\Gamma_{a,M}} W_a\dd\mu .
\end{equation}
Indeed, on an orbit with $\omega_a>0$ there are exactly $M^k \omega_a$
representatives belonging to $\mathcal C$, out of $M^K$ total.
Average over the orbit and use translation invariance.

Insert \eqref{eq:convex} in \eqref{eq:coset} and integrate over
representatives $x_0$ with measure $M^{-k}\dd\mu(x_0)$. The sum
over $U_M$ on the left cancels $M^{-k}$. Equation~\eqref{eq:orbit}
bounds the integral on $E_M$ by
\[
 (1+O_k(M/N+p^{-\beta}))g^{-\beta/m}
             M^{-K}\E_a\int W_a B_a^{r-P}\dd\mu .
\]

\emph{The new height.}
For $B_a>0$, the substitution in \eqref{eq:progression} gives
\[
 M^{-K}\int W_a B_a^{r-P}\dd\mu
     =(ML_a/N)^K B_a^r Y_{L_a}(h_a),\qquad
 h_a=H-\log\big(M\sqrt{L_a/N}\, B_a\big),
\]
where $Y_{L_a}$ uses the normalized subsequence. The power $B_a^r$
is precisely the one controlled by \eqref{eq:mass}.
The total average weight $(ML_a/N)^K B_a^r$ is at most
$1+O_k(M/N)$, by factoring off one $ML_a/N$. Terms with
$B_a<M^{-1/4}$ contribute $O_k(M^{-r/4}R)$ on average.
Otherwise $M^{-1/4}\le B_a\le(2M)^{1/r}$ by \eqref{eq:mass}.
As $p\ge e^{\alpha H}$, $M\le e^{H/(8k)}$ and $N\ge e^{2H}$,
\[
 0\le h_a=H-\tfrac12\log M-\log B_a+O(M/N)
                                  \le (1-\alpha/8)H
\]
for all sufficiently large $H$. Each $L_a$ is strictly less
than $N$. Finally,
$\sum_{j\ge0}p^{-j\beta/m}=1+O_k(p^{-\beta/m})$.
Summing over the assigned moduli and bounding each exponentially
small error by its coefficient times $R$ proves \eqref{eq:contract}.
\end{proof}

\section{Closing the estimate}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The contribution to $Y_N(H)$ outside $\Omega$ is
$O(e^{-\Delta H}R)$ by applying \eqref{eq:record} on intervals
of unit logarithmic width and summing the exponential weights.
On $\Omega\setminus E$ use \eqref{eq:bandcost}. Proposition~\ref{pr:projection} gives
for some $c>0$ and large $H\le\frac12\log N$,
\begin{equation}\label{eq:gain}
 Y_N(H)\le
   \max_{\substack{1\le L<N\\0\le h\le(1-\alpha/8)H}}Y_L(h)
                            + C e^{-cH}R .
\end{equation}
Fix $0<\kappa<c$ and put $A(H)=1-\frac12 e^{-\kappa\max(H,0)}$.
Consider
\[
            D=\max_{N\le X,\ \av b\le1,\ H\in\R} Y_N(H)/A(H).
\]
Then $R\le D\le2R$. At a maximizing triple we can take
$H\le\frac12\log N$, since at higher centers the kernel decreases
on the entire range of $\log |F_N|$. If $H$ is large, \eqref{eq:gain}
implies
\[
          A(H)-A((1-\alpha/8)H)\le C e^{-cH}.
\]
The left side is at least $\frac12 e^{-\kappa H}$ for all sufficiently
large $H$, which is impossible. Thus $H\le H_*$ at the maximum,
where $H_*$ is a constant independent of $X$.

The contribution with $|F_N|>e^{H_*+T}$ is $O(e^{-T}R)$ by
\eqref{eq:record} and geometric summation. Take a fixed $T$ so
large that it is at most $D/4$. At the maximum this gives
\[
              D/2\le e^{2K(H_*+T)}+D/4 .
\]
This bounds $R$ independently of $X$. Now \eqref{eq:record}
implies \eqref{eq:weak}, proving the theorem.
\end{proof}

\section{Applications of the distribution estimate}\label{sec:applications}

\subsection{Translation before cutting the multiplier}
We first prove \eqref{eq:restricted}. Denote the kernel of $A_N$
by $a_N=N^{-1}\sum_{n=1}^N\delta_{\ga(n)}$ and its Fourier transform
by $m_N(x)=N^{-1}\sum_{n=1}^Ne(-x\cdot\ga(n))$. Theorem~\ref{th:main}
gives
\begin{equation}\label{eq:kernelweak}
 \mu\{|m_N|>v\}\ll_k N^{-K}v^{-P}\qquad(v>0).
\end{equation}
For $h\in\Z$ define an affine automorphism of $\Z^k$ by
\[
 (\mathcal T_h z)_j=h^j+\sum_{i=1}^j\binom ji h^{j-i}z_i
                   \qquad(1\le j\le k).
\]
It has triangular linear part with diagonal one, and
$\mathcal T_h\ga(n)=\ga(n+h)$. Positivity gives
\begin{equation}\label{eq:transfer}
 a_N(z)\le \frac2N\sum_{h=1}^N a_{2N}(\mathcal T_h z).
\end{equation}
For fixed $z\in\Z^k$, the polynomial $(\mathcal T_h z)_j$ in $h$
is monic of degree $j$ with integral coefficients. Thus
\[
 b_z(x)=\frac1N\sum_{h=1}^N e(x\cdot\mathcal T_h z)
\]
has the same modulus distribution as $m_N$. The coefficient map
is triangular unimodular and the constant term gives just a phase.

Let $S=\{|m_{2N}|>v\}$ and write $a_{2N}=a^{\mathrm{lo}}+a^{\mathrm{hi}}$
by splitting its Fourier transform on $S^c$ and $S$. For each $h$
the kernel $a^{\mathrm{lo}}(\mathcal T_h z)$ has convolution norm
at most $v$ on $\ell^2$. This follows from Plancherel, since the
affine change induces a torus automorphism and a phase. Hence the
averaged low part of \eqref{eq:transfer} has norm at most $2v$.
For the high part Fourier inversion gives
\[
 \left|\frac2N\sum_{h=1}^N a^{\mathrm{hi}}(\mathcal T_h z)\right|
 \le 2\int_S |m_{2N}(x)b_z(x)|\dd\mu(x)
 \ll_k N^{-1}\mu(S)^{1-2/P}
 \ll_k N^{-K}v^{2-P}.
\]
Indeed, for either factor $g$, integration of the minimum of
$\mu(S)$ and the right side of \eqref{eq:kernelweak} yields
$\int_S |g|^2\ll_k N^{-1}\mu(S)^{1-2/P}$, and Cauchy--Schwarz
gives the product estimate. This is the step where averaging the
translates gains a full power of $v$ over the bound obtained from
$\int_S |m_{2N}|$ alone.

Let $M=|E|\,|G|>0$. Testing \eqref{eq:transfer} on the two sets
now gives
\[
 \langle A_N\one_E,\one_G\rangle
       \ll_k v\sqrt M+N^{-K}v^{2-P}M.
\]
Taking $v=(N^{-K}\sqrt M)^{1/(P-1)}$ gives \eqref{eq:restricted}.
The empty set case is immediate.
The scaling in this estimate can be checked by taking
$E=\prod_{j=1}^k[-N^j,N^j]\cap\Z^k$ and $G$ the box with
twice the side lengths. The pairing is $|E|$ and
$(|E|\,|G|/N)^c\asymp_k N^{(2K-1)c}=N^K$.

\subsection{Summing on the scaling line}
We finish the proof of Theorem~\ref{th:frac}. Use bilinear
coordinates $x=1/p_0$, $y=1-1/q_0$, and write $\alpha=1-\lambda$.
The three conditions become
\[
 x+y\ge1+\alpha/K,\qquad x>\alpha,\qquad y>\alpha .
\]
For necessity, test on a point mass and repeat with the adjoint.
The kernel belongs to $\ell^{q_0}$ only if $y>\alpha$, and the
reflected kernel belongs to $\ell^{p_0'}$ only if $x>\alpha$.
For the remaining condition use the box $|z_j|\le 2N^j$ as input.
On $|z_j|\le N^j$ the output is at least a constant times
$N^\alpha$. Comparison of the two norms gives the result.

For sufficiency put $a=|E|$, $b=|G|$, $D=\min(a,b)$ and $M=ab$.
We may take $D\ge1$. The two mass bounds, the pointwise kernel
bound and \eqref{eq:restricted} yield
\begin{equation}\label{eq:dyadicfrac}
 \langle I_\lambda\one_E,\one_G\rangle
 \ll_k \sum_{N=1,2,4,\ldots} N^\alpha
                  \min\{D,M/N,(M/N)^c\}.
\end{equation}
Here each block $N/2<n\le N$ was bounded by a constant times
$N^\alpha A_N$ on nonnegative functions.

Suppose first $0<\alpha<c$. Split at $N=M D^{-1/c}\ge1$,
using $D$ below the split and $(M/N)^c$ above. The two geometric
series give
\[
 \langle I_\lambda\one_E,\one_G\rangle
 \ll_{k,\alpha} D^{1-\alpha/c} M^\alpha
 =\min\{a^\alpha b^\eta,a^\eta b^\alpha\},\qquad
 \eta=1-(1-1/K)\alpha .
\]
We have $\alpha<\eta$ and $\alpha+\eta=1+\alpha/K$.

Here are the details of the strong estimate on the open segment
between these two exponent pairs. For $\alpha<x,y<\eta$ with
$x+y=\alpha+\eta$, choose $\delta>0$ so that both $(x\pm\delta,
y\mp\delta)$ lie on the segment. For nonnegative finitely supported
$f,g$, split them into level sets $E_j=\{2^j\le f<2^{j+1}\}$ and
$G_j$ defined similarly. Group the nonempty sets by cardinality, writing
\[
 U_i=2^{ix}\sum_{2^i\le|E_j|<2^{i+1}}2^j,\qquad
 V_i=2^{iy}\sum_{2^i\le|G_j|<2^{i+1}}2^j .
\]
The sum over amplitudes in each group is bounded by twice its
largest term. Thus $\|U\|_{\ell^{1/x}}\lesssim\|f\|_{\ell^{1/x}}$
and likewise for $V,g,y$. Taking the better of the two restricted
estimates bounds the pairing by a constant times
\[
 \sum_{i,l}U_i V_l 2^{-\delta|i-l|}
 \lesssim_\delta \|U\|_{\ell^{1/x}}\|V\|_{\ell^{1/y}},
\]
by H\"older on each diagonal and $y\ge1-x$. This proves the
strong estimate on the segment. When $x+y>\alpha+\eta$ and
$x,y>\alpha$, one can decrease the coordinates to an interior
point of the segment. Inclusion of sequence spaces then suffices.

If $\alpha\ge c$, choose $\alpha<\alpha'<\min(x,y)$. Increase
the exponent of $N$ in \eqref{eq:dyadicfrac} to $\alpha'$.
Using $(M/N)^c$ up to $N=M$ and $M/N$ thereafter gives
$O_{k,\alpha'}(M^{\alpha'})$. This implies the strong estimate
directly. Indeed $\sum_j 2^j|E_j|^{\alpha'}\lesssim
\|f\|_{\ell^{1/x}}$, since after normalizing the norm to one only
$j\le0$ occur and $|E_j|\le2^{-j/x}$. Apply the same observation
to $g$. Positivity and approximation complete the proof of
Theorem~\ref{th:frac}.

As a direct consequence, at any pair with
$0<\alpha=K(1/p_0-1/q_0)<\min(1/p_0,1-1/q_0)$ we obtain
\[
 \|A_N f\|_{\ell^{q_0}}\ll_{k,p_0,q_0}
                     N^{-\alpha}\|f\|_{\ell^{p_0}} .
\]
Indeed $|A_N f|\le N^{-\alpha}I_{1-\alpha}|f|$. The box test
above gives the reverse inequality for the operator norm. This
consequence uses only the unweighted weak estimate.

\subsection{Odd inhomogeneous systems}
Write $R_{2s-1}(N;z)$ for the number of representations
\[
 z=\sum_{i=1}^s\ga(n_i)-\sum_{i=1}^{s-1}\ga(l_i),
 \qquad n_i,l_i\in[1,N]\cap\Z .
\]
The translation argument of Glidewell \cite[Section~3]{Gl}
gives the useful comparison
\begin{equation}\label{eq:odd}
 \frac{J_{s,k}(N)}{N}
 \le\sup_{z\in\Z^k} R_{2s-1}(N;z)
 \le\frac{J_{s,k}(2N)}{N}.
\end{equation}
The left inequality follows by averaging over $z=\ga(n)$.
For the right one, translate every summand by $h\in[1,N]$ in
the parameter. The new target is $\mathcal T_h z$ because the
numbers of positive and negative signs differ by one. Summing
the enlarged counts in $[1,2N]$ over $h$ and using orthogonality
bounds $N R_{2s-1}(N;z)$ by
\[
 \int_{\T^k}|2N m_{2N}|^{2s-1}|N b_z|\dd\mu
 \le J_{s,k}(2N)^{1-1/(2s)}J_{s,k}(N)^{1/(2s)}.
\]
This proves \eqref{eq:odd}. In particular the supremum has order
$N^{s-1}$ for $1\le s<K$, and is $O_k(N^{K-1}\log(2N))$
at $s=K$. The preceding proof of the scaling-line estimate
bypasses this last logarithm by using the distribution function.

\subsection{Variation of partial sums}
For $\rho>2$ let
\[
 \cV_\rho(x)=\sup_{\mathcal I}
 \left(\sum_{I\in\mathcal I}\left|
      \sum_{n\in I} b_n e(x\cdot\ga(n))\right|^\rho\right)^{1/\rho},
\]
where $\mathcal I$ ranges over families of pairwise disjoint
integer subintervals of $[1,N]$. In particular $\cV_\rho$ dominates
the maximum over all single intervals.

\begin{corollary}\label{co:var}
For admissible $b$,
$\mu\{\cV_\rho\ge u\sqrt N\}\ll_{k,\rho}u^{-P}$.
All the estimates in \eqref{eq:all} hold with $\cV_\rho$ in place
of the modulus of the sum, allowing dependence on $\rho$.
\end{corollary}
\begin{proof}
By monotonicity take $2<\rho\le3$. Pad $b$ by zeros up to a power
of two $N'$ with $N\le N'<2N$. Each interval splits into maximal
dyadic subintervals with at most two of each size, since only the
two boundary parents can fail to lie in the interval. Write $S_J$
for the unnormalized sum on a dyadic interval $J$. Minkowski in
the family index and disjointness give
\[
 \cV_\rho\le 2\sum_{j=0}^{\log_2 N'}
 \left(\sum_{J:\,|J|=N'2^{-j}}|S_J|^\rho\right)^{1/\rho}.
\]
For a measurable set $E$ of measure $a>0$, Theorem~\ref{th:main},
translation in the parameter and integration of the tail give
\[
 \int_E |S_J|^\rho\dd\mu
  \ll_{k,\rho} |J|^{\rho/2} B_J^\rho a^{1-\rho/P},\qquad
 B_J=\left(|J|^{-1}\sum_{n\in J}|b_n|^r\right)^{1/r}.
\]
At fixed depth $\sum_J B_J^\rho\le2^j$ since $\rho\le r$.
H\"older on $E$ therefore bounds the integral of the depth-$j$
term by $O_{k,\rho}(\sqrt{N'}\, a^{1-1/P}2^{j(1/\rho-1/2)})$.
Sum the convergent series and take $E=\{\cV_\rho\ge u\sqrt N\}$.
This gives the weak bound. The moment estimates follow as in
Corollary~\ref{co:mom}, using $\cV_\rho\le\sum_n|b_n|\le N$
for admissible coefficients.
\end{proof}

\appendix

\section{The finite-ring cone estimate}\label{app:cone}

We give the argument for \eqref{eq:cone} so the small power
loss needed in the exceptional-set bound has no dependence on
unspecified uniformity in the prime. All notation in the appendix
is local to it. In particular $K$ below denotes a decoupling
constant. We prove the two inequalities used in Section~2.
\subsection*{The reduction}

Fix a prime $p>d\ge2$. Write $R_M=\Z/p^M\Z$,
$X_{M,d}=R_M^d$ and $\chi_\xi(x)=\exp(2\pi i x\cdot\xi/p^M)$.
Use normalized counting measure $\mu$. Set
$\gamma_d(t)=(t,t^2,\ldots,t^d)$ and
$v_j(t)=\gamma_d^{(j)}(t)/j!$.
For a label $I=c\bmod p^k$ the cap of depth $k$ is the coset
\[
 C_I=\gamma_d(c)+L_I,\qquad
 L_I=\sum_{j=1}^d p^{jk}R_M v_j(c).
\]
We assume $M\ge dn$ and $0\le k\le n$. The identity
$v_j(c+u)=\sum_{l=j}^d\binom lj u^{l-j}v_l(c)$ and the
Taylor formula for $\gamma_d$ imply independence of representatives
and nesting under refinement. Labels are viewed as nodes of the
$p$-ary tree. At depth $n$ let $f_\theta$ be arbitrary functions with
$\supp\widehat f_\theta\subset C_\theta$, and for every node let
$F_I=\sum_{\theta\subseteq I}f_\theta$.

Write $P_m=m(m+1)$. Define $D_{m,p}(n)$ to be the optimal constant
in dimension $m$, uniformly over $M\ge mn$, in
\begin{equation}\label{eq:dec}
 \left\|\sum_{\theta\bmod p^n}f_\theta\right\|_{P_m}
 \le D_{m,p}(n)
      \left(\sum_\theta\norm{f_\theta}{P_m}^2\right)^{1/2}.
\end{equation}
Define $K_{m,p}(n)$ with the same exponent and the same angular
labels, uniformly over $M\ge mn$, on $X_{M,m+1}$, using the sectors
\[
 \left\{(\rho,\xi):\rho\in R_M^\times,\quad
                      \xi\in\rho C_\theta\right\},
\]
where the cap is formed in dimension $m$. Put
$D_{m,p}^*(n)=\max_{1\le h\le n}D_{m,p}(h)$ and similarly for $K^*$.
In dimension one both constants are one by disjointness and
orthogonality.

\begin{theorem}\label{thm:reduction}
For $n\ge1$, $P=P_d$ and $q=P_{d-1}$,
\begin{equation}\label{eq:main}
 D_{d,p}(n)
 \le C_d\big(p(n+1)\big)^{C_d}
       \left(K_{d-1,p}^*(n)D_{d-1,p}^*(n)\right)^{q/P}.
\end{equation}
\end{theorem}

We will prove Theorem~\ref{thm:reduction}. In the remainder abbreviate
$A=D_{d-1,p}^*(n)$ and $K=K_{d-1,p}^*(n)$. Define the two size parameters
\[
 U^2=\sum_\theta\norm{f_\theta}{\infty}^2,\qquad
 E=\sum_\theta\norm{f_\theta}{2}^2 .
\]
For any node $I$ let $U_I^2,E_I$ denote the sums restricted to
$\theta\subseteq I$.

\subsection*{Selecting labels}

For $d$ disjoint nodes $I_i=c_i\bmod p^{a_i}$, define
\[
 \nu_{ij}=\vord(c_i-c_j),\quad
 \ell_i=\max_{j\ne i}\nu_{ij},\quad
 \sigma_i=\sum_{j\ne i}\nu_{ij},\quad
 \sigma_*=\max_i\sigma_i .
\]
These valuations are independent of representatives.
We use only tuples satisfying
\begin{equation}\label{eq:balanced}
 a_i=\ell_i+1,\qquad
                 \sigma_*-\sigma_i+\ell_i\le n\quad (1\le i\le d).
\end{equation}
The second condition will enter at the terminal caps.

\begin{lemma}\label{lem:selection}
At each point, writing $F=\sum_\theta f_\theta$, one has
\[
 |F|\le B
 \max\left(\max_\theta |f_\theta|,
           \max_{(I_1,\ldots,I_d)} \min_i |F_{I_i}|\right),
 \qquad B=C_d\big(p(n+1)\big)^{C_d},
\]
where the second maximum ranges over the disjoint tuples in
\eqref{eq:balanced}, and an empty maximum is zero.
\end{lemma}

\begin{proof}
Begin at the root. At a current node $I$ of depth $a$ put
$\beta=|F_I|$. We may suppose $\beta>0$.
If $n-a<d-1$ use $\beta\le p^{d-1}\max_{\theta\subseteq I}|f_\theta|$.
Otherwise search the next
$s=\lfloor(n-a)/(d-1)\rfloor$ levels. Start with $I$ active and
expand only active nodes. Keep a child $J$ active when
$|F_J|>\beta/(10dp(n+1))$.

If a level has at least $d$ active nodes, take $d$ of them. For each
one, choose the ancestor at depth $\ell_i+1$ where $\ell_i$ is the
largest common prefix length with any other chosen node. These
ancestors are disjoint and active, and their pairwise common prefix
lengths are unchanged. Each $\nu_{ij}$ lies between $a$ and $a+s-1$.
Comparing $\sigma_i$ with $\sigma_j$ cancels the common term
$\nu_{ij}$, so
\[
 \sigma_*-\sigma_i+\ell_i
 \le (d-2)(s-1)+a+s-1\le n.
\]
The resulting tuple meets \eqref{eq:balanced}.

If no such level occurs, at most $p(d-1)$ children are discarded at
each step. The sum of their moduli over the search is at most
$\beta/10$. Telescoping the sums shows that one active node at
depth $a+s$ has modulus at least $\beta/(2(d-1))$. Restart there.
As $s\ge(n-a)/(2(d-1))$, the number of restarts is
$O_d(\log(n+1))$. Multiplication of the losses gives the claim.
\end{proof}

\subsection*{Truncation and sector estimates}

Fix a tuple in \eqref{eq:balanced}. In this section we work within
one group $I_i$ at a time, assuming its $U_{I_i}=1$ and temporarily
writing $E_i=E_{I_i}$. Choose a threshold $t_i>4$ and let
$\lambda_i=100p(n+1)/t_i$. Starting at the leaves, define for
$J\subseteq I_i$
\[
 H_J=\begin{cases}
 f_J &\text{at depth }n,\\
 \sum_{J'\ \mathrm{child\ of}\ J}G_{J'}&\text{otherwise},
 \end{cases}
 \qquad G_J=H_J\one_{\{|H_J|\le\lambda_i\}}.
\]
Both spectra lie in $C_J$. This follows inductively by nesting
and because $|H_J|$ is invariant under the annihilator $L_J^\perp$,
so that the truncation multiplier has spectrum in $L_J$.
For depths $k\ge a_i$ put
\begin{align*}
 S_{i,k}&=\sum_{\substack{J\subseteq I_i\\\mathrm{depth}(J)=k}}|G_J|^2,\\
 B_{k,J}&=|H_J|^2-\sum_{J'\ \mathrm{child\ of}\ J}|G_{J'}|^2,\qquad
 B_{i,k}=\sum_{\substack{J\subseteq I_i\\\mathrm{depth}(J)=k}}B_{k,J}
 \quad(k<n).
\end{align*}
Then $S_{i,n}\le1$ and $S_{i,k}\le S_{i,k+1}+B_{i,k}$.

\begin{lemma}\label{lem:increment}
For $a_i\le k<n$,
\begin{equation}\label{eq:increment}
 \int |B_{i,k}|^q
 \le p^{3q/2}\lambda_i^q(n+2)(KA)^q E_i .
\end{equation}
\end{lemma}
\begin{proof}
The spectrum of $B_{k,J}$ comes from cross terms of distinct children
of $J=c\bmod p^k$. Thus every frequency has the form
$\sum_{j=1}^d p^{jk}z_jv_j(c)$ with $z_1$ a unit, by the distinct
first-coordinate residues at depth $k+1$. Divide by $p^k$ and pass
to the quotient ring $R_{M-k}$. Divide the resulting coordinate $l$
by the unit $l$. The new vector is
\[
 \left(z_1,\quad z_1\gamma_{d-1}(c)+
           \sum_{j=2}^d \frac{p^{(j-1)k}z_j}{j}
                 v_{j-1}^{[d-1]}(c)\right),
\]
where the superscript indicates the ambient dimension. This follows
from $\binom lj/l=\binom{l-1}{j-1}/j$. Hence the new vector belongs
to the sector with label $J$. These changes preserve the probability
norm, since all original frequencies are divisible by $p^k$ and
coordinatewise dilations by units are invertible. As
$M-k\ge(d-1)k$, the sector inequality gives
\[
 \norm{B_{i,k}}q\le K\left(\sum_J \norm{B_{k,J}}q^2\right)^{1/2},
\]
summing over the indicated nodes.

Write $b_J=\sum_{\theta\subseteq J}\norm{f_\theta}q^2$.
Projecting the spectra to the first $d-1$ coordinates gives caps
in that dimension. Applying \eqref{eq:dec} for each fixed last
spatial variable, then Minkowski in $L^{q/2}$, yields
$\norm{F_J}q\le A b_J^{1/2}$. Outside the union of the sets
$|F_L|>\lambda_i$ for $L\subseteq J$ including $J$ there is no
truncation in this subtree, and on the union $|G_J|\le\lambda_i$.
Consequently
\[
 \int |G_J|^q\le \int |F_J|^q+\sum_{L\subseteq J}\int |F_L|^q
 \le(n+2)A^q b_J^{q/2}.
\]
For the last inequality sum at each depth using $q/2\ge1$.
It follows that
\begin{align*}
 \norm{B_{k,J}}q
 &\le p\sum_{J'\ \mathrm{child\ of}\ J}\norm{G_{J'}}{2q}^2
 \le p\lambda_i\sum_{J'\ \mathrm{child\ of}\ J}\norm{G_{J'}}q\\
 &\le p^{3/2}\lambda_i(n+2)^{1/q} A b_J^{1/2}.
\end{align*}
Finally $b_{I_i}\le E_i^{2/q}$ by interpolation between $L^2$ and
$L^\infty$ followed by H\"older in the leaf index, since $U_{I_i}=1$.
These estimates imply \eqref{eq:increment}.
\end{proof}

\subsection*{Transversality at simultaneous congruence scales}

The tangent directions of the selected caps may coincide modulo
$p$. We keep track of how many powers of $p$ each direction loses
through the factors $c_i-c_j$. The shift by $\sigma_i$ below
lets us compare their first nonzero digits at a common precision.

Let $L$ be the integer matrix determined by
\begin{equation}\label{eq:L}
 (L\gamma_d'(t))_j=d!\prod_{l\ne j}(t-c_l).
\end{equation}
Indeed, expressing the right side in the coordinates
$1,2t,\ldots,dt^{d-1}$ requires only division by integers from $1$
through $d$. We do not require that $L$ be invertible modulo $p$.

\begin{lemma}\label{lem:direction}
For $t\equiv c_i\bmod p^{a_i}$, the vector
$p^{-\sigma_i}Lv_1(t)$ is integral and modulo $p$ is a nonzero
multiple of the $i$th coordinate vector. For $j\ge2$,
\begin{equation}\label{eq:direction}
 \vord\big(Lv_j(t)\big)\ge\sigma_i-(j-1)\ell_i ,
\end{equation}
where the valuation of a vector is the minimum of its coordinate
valuations.
\end{lemma}
\begin{proof}
For $l\ne i$ the valuation of $t-c_l$ is $\nu_{il}$, and
$\vord(t-c_i)\ge\ell_i+1$. Thus the $i$th component in \eqref{eq:L}
has valuation $\sigma_i$ and all others have strictly larger valuation.
For higher derivatives the component of $Lv_j(t)$ is $1/j$ times
the coefficient of $z^{j-1}$ in the corresponding product in
\eqref{eq:L} evaluated at $t+z$. Assign $t-c_i$ the lower bound
$\ell_i$ and all other factors their true valuations.
Each product starts with assigned sum at least $\sigma_i$.
Removing $j-1$ factors lowers this sum by at most $(j-1)\ell_i$.
The integer $j$ is a unit, proving the lemma.
\end{proof}

When the range below is nonempty, take a common index
\begin{equation}\label{eq:h}
 h_0=\max_i(a_i+\sigma_i)\le h\le n+\sigma_*-1,\qquad
 k_i=h-\sigma_i ,
\end{equation}
use the subgroup
\[
 V_h=\{p^{M-h}L^t y : y\in X_{M,d}\}\subseteq X_{M,d}.
\]
Here $h\le dn\le M$. A frequency $\xi$ restricts to the character
with parameter $L\xi\bmod p^h$ when the subgroup is parametrized by
$y$. The parametrization need not be injective. Uniform measure
pushes forward to uniform measure. Writing $s_i=\min(k_i,n)$,
consider a depth-$s_i$ node $J\subseteq I_i$ with representative
$t$.

When $k_i<n$, the image $LC_J\bmod p^h$ is a singleton.
Indeed by \eqref{eq:direction} every error term $p^{js_i}Lv_j(t)$
has valuation at least
$\sigma_i+s_i+(j-1)(s_i-\ell_i)\ge h$.
When $k_i\ge n$ one has instead
\begin{equation}\label{eq:last}
 LC_J\subseteq L\gamma_d(t)+p^nR_M Lv_1(t)\pmod{p^h}.
\end{equation}
The terms of order at least two have valuation at least
$\sigma_i+2n-\ell_i\ge n+\sigma_*>h$ by \eqref{eq:balanced}.
Thus a terminal cap might retain variation, but it is confined to
one direction.

\begin{lemma}\label{lem:orth}
For every tuple of nodes $J_i\subseteq I_i$ at depths $s_i$ as above,
the sets of residues
\[
           LC_{J_1}+\cdots+LC_{J_d}\pmod{p^h}
\]
are pairwise disjoint as the tuple varies.
\end{lemma}
\begin{proof}
Compare two residues in group $i$. If the node labels differ, take
representatives $t,t'$ and put $b=\vord(t-t')$.
Then $a_i\le b<s_i$. Taylor expansion and Lemma~\ref{lem:direction}
give
\[
 L\gamma_d(t)-L\gamma_d(t')\equiv (t-t')Lv_1(t')
                    \pmod{p^{\sigma_i+b+1}},
\]
since $b>\ell_i$. All cap errors vanish at this precision.
The difference therefore has valuation $\sigma_i+b<h$ and its
leading digit is a nonzero multiple of the $i$th coordinate vector.
If the node labels agree, either the residues agree or, by
\eqref{eq:last}, the difference again has this leading direction.
In a vanishing sum of differences modulo $p^h$, take the smallest
valuation less than $h$. The terms at that valuation have independent
leading directions and cannot cancel. Therefore all differences
vanish modulo $p^h$, forcing equality of every node label.
\end{proof}

\subsection*{The last large increment}

\begin{lemma}\label{lem:stop}
Assume independent normalization $U_{I_i}=1$ for all $i$ and
$t_i>4$. Then
\begin{equation}\label{eq:stop}
 \mu\!\left(\bigcap_i\{|F_{I_i}|>t_i\}\right)
 \le C_d\big(p(n+1)\big)^{C_d}(KA)^q
           \left(\prod_i t_i^{-2}\right)
           \sum_i t_i^{-q} E_i.
\end{equation}
\end{lemma}
\begin{proof}
In group $i$, if $B_{i,k}(x)\le1/n$ for every $b\le k<n$ with
$a_i\le b\le n$, then $S_{i,k}(x)\le2$ for $b\le k\le n$.
At the leaves the sum of absolute values removed by truncation
is at most $1/\lambda_i$. At each previous depth $k\ge b$ it is at
most
\[
 \lambda_i^{-1}\sum_{\substack{J\subseteq I_i\\\mathrm{depth}(J)=k}}
                        |H_J|^2
 \le p\lambda_i^{-1} S_{i,k+1}\le 2p/\lambda_i .
\]
Telescoping shows
\begin{equation}\label{eq:approx}
 \left|F_{I_i}(x)-
    \sum_{\substack{J\subseteq I_i\\\mathrm{depth}(J)=b}}G_J(x)\right|
 \le t_i/10.
\end{equation}

For a point in the event of \eqref{eq:stop}, every group must have
some increment $B_{i,k}>1/n$ with $a_i\le k<n$, since otherwise
\eqref{eq:approx} with $b=a_i$ and $|G_{I_i}|\le\sqrt2$ contradict
$|F_{I_i}|>t_i$. In particular the event is empty if any $a_i=n$.
Assign the point to the largest index
\[
       h=\max\{k+\sigma_i:B_{i,k}(x)>1/n,\ a_i\le k<n\}.
\]
Since each group contributes such an increment, $h\ge h_0$.
Also $h\le n+\sigma_*-1$, as required in \eqref{eq:h}. Fix $h$ and define $k_i$
as in \eqref{eq:h}. If $k_i<n$ put
\[
 T_i=\sum_{\substack{J\subseteq I_i\\\mathrm{depth}(J)=k_i}}H_J.
\]
Then $|T_i(x)|>t_i/2$ by \eqref{eq:approx} with $b=k_i+1$ and
$S_{i,k_i+1}(x)\le2$. If $k_i\ge n$ put $T_i=F_{I_i}$, which
needs no approximation.

On the full coset $V=x+V_h$, for every $k_i<n$ the quantities
$B_{i,k_i}$ and $S_{i,k_i+1}$ are constant, since all the involved
functions before taking absolute values have spectra in individual
depth-$k_i$ caps whose images modulo $p^h$ are singletons.
Thus $V$ is contained in the union of the events
$\{B_{i,k_i}>1/n\}$ over the groups with $k_i<n$, and on all of $V$
\[
 \sum_{\substack{J\subseteq I_i\\\mathrm{depth}(J)=k_i}}|H_J|^2
 \le p S_{i,k_i+1}\le 2p.
\]
For $k_i\ge n$, one has $\sum_{\theta\subseteq I_i}|f_\theta|^2\le1$
everywhere by normalization.

Expand $\prod_i T_i$ into a sum over tuples of node labels at depths
$s_i$. Lemma~\ref{lem:orth} gives orthogonality of the product terms
on $V$. Consequently
\[
 \E_V \left|\prod_i T_i\right|^2
 =\E_V\prod_i\left(\sum_{J_i}|Y_{J_i}|^2\right)
 \le (2p)^d ,
\]
where $\E_V$ denotes the probability average, and $Y_{J_i}$ is
$H_{J_i}$ for $k_i<n$ and $f_{J_i}$ otherwise. The fraction of $V$
assigned to $h$ is thus at most $(8p)^d\prod_i t_i^{-2}$ by
Chebyshev. Sum over all cosets containing an assigned point and then
over $h$. The total is at most
\[
 (8p)^d \left(\prod_i t_i^{-2}\right)
 \sum_i\sum_{k=a_i}^{n-1} \mu\{B_{i,k}>1/n\}.
\]
Use Chebyshev with exponent $q$ and \eqref{eq:increment} to conclude.
\end{proof}

\subsection*{Summation and interpolation}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
Normalize the global parameter $U=1$. For $\alpha>4B$ the selection
lemma produces a tuple with all $|F_{I_i}|>\tau=\alpha/B$, because
every leaf has modulus at most one. Ignore groups with $U_{I_i}=0$.
Divide each group by $U_{I_i}$ and apply Lemma~\ref{lem:stop}
at $t_i=\tau/U_{I_i}$ with normalized energy $E_i=E_{I_i}/U_{I_i}^2$.
Since $P=2d+q$, the bound for a given tuple is
\[
 C_d\big(p(n+1)\big)^{C_d}
   (KA)^q\, \alpha^{-P}
 \left(\prod_i U_{I_i}^2\right)
        \sum_i U_{I_i}^{q-2}E_{I_i}.
\]
For any fixed depth vector $(a_1,\ldots,a_d)$ the sum of its mass
factors over the tuples is at most $dE$. Indeed $q\ge2$,
$U_J\le1$, and at each depth the $U_J^2$ sum to one and the $E_J$
sum to $E$. One can therefore drop the tuple constraints for
this upper bound. There are at most $(n+1)^d$ depth vectors.
The low part $\{|F|\le4B\}$ costs at most $(4B)^{P-2}E$ in the
$P$th moment by orthogonality. For the high part, summing dyadic
levels up to the trivial pointwise bound $p^{n/2}$ gives at most
$O(1+n\log p)$ terms. After restoring $U$ we obtain
\begin{equation}\label{eq:interp}
 \norm{F}P\le R\, U^{1-2/P} E^{1/P},\qquad
 R=C_d\big(p(n+1)\big)^{C_d}(KA)^{q/P}.
\end{equation}

To pass to \eqref{eq:dec} it suffices first to take $M=dn$.
Indeed for larger $M$ one can restrict to cosets of the subgroup
$p^{M-dn} X_{M,d}$, where all spectra reduce modulo $p^{dn}$
and remain inside the required caps. Minkowski in $L^{P/2}$ of
the coset variable recombines the square sums. For $M=dn$, normalize
$\sum_\theta\norm{f_\theta}P^2=1$. For each nonzero leaf decompose
by the relative amplitude $|f_\theta|/\norm{f_\theta}P$ into dyadic
levels down to $p^{-2n}$ and one remainder below that threshold.
The upper endpoint is at most $p^{d^2n/P}$ by counting atoms.
These truncations preserve the caps by the annihilator argument.
The total remainder is bounded pointwise by $p^{-2n}p^{n/2}\le1$.
For a common relative level $[L,2L)$ and the resulting functions
$g_\theta$ one has
\[
 U(g)\le2L,\qquad
 E(g)\le L^{2-P}\sum_\theta\norm{f_\theta}P^2=L^{2-P}.
\]
Thus \eqref{eq:interp} bounds the sum at this level in $L^P$
by $2R$. Summing the $O_d(1+n\log p)$ levels and absorbing this
factor in the polynomial proves the theorem.
\end{proof}

\subsection*{Radial localization}
Here the angular dimension is denoted by $m$. The purpose of the next lemma is to use one radial subdivision for an arbitrary number of angular refinements.
\begin{lemma}\label{lem:cone}
For any $1\le r\le h$,
\[
 K_{m,p}(h)\le p^{mr} \big(D^*_{m,p}(r)\big)^{\lceil h/r\rceil}.
\]
\end{lemma}
\begin{proof}
Partition the radial coordinate into classes $\rho\equiv \rho_0\bmod p^{mr}$. Their Fourier projections are contractions on every $L^q$ for $q\ge1$, since they are modulated averages over subgroups. By the triangle inequality it costs at most $p^{mr}$ to work with one such class throughout the argument.

Consider a common prefix $c_0\bmod p^a$ of the angular labels, and let $b=\min(r,h-a)>0$. We decouple the descendants at depth $a+b$ with cost $D_{m,p}(b)$. Use the invertible change of frequency coordinates
\[
 \xi-\rho\gamma_m(c_0)=\sum_{j=1}^m w_j v_j(c_0)
\]
retaining $\rho$ as the first coordinate. The dual change in physical variables preserves the probability measure. Writing $c=c_0+p^a t$ yields
\[
 w_j\in p^{ja} R_M,\qquad
 (w_j/p^{ja})_{j=1}^m\in
 \rho\bigg(\gamma_m(t)+\sum_{k=1}^m p^{k(h-a)}R_M v_k(t)\bigg)
\]
where the vector inclusion is taken modulo $p^{M-ja}$ in coordinate $j$. This follows by the Taylor expansion of the $v_k$. Reducing all coordinates modulo $p^{mb}$ is legitimate since $M-ja\ge m(h-a)\ge mb$. The resulting vectors lie in $\rho_0 C_{t\bmod p^b}$ for depth-$b$ caps over $R_{mb}$.

Fix the first physical variable. The other variables enter only through their residues modulo $p^{M-ja}$ in coordinate $j$. First pass to these quotient groups $R_{M-ja}$. In each quotient partition into cosets of the subgroup of order $p^{mb}$, parametrized by $p^{M-ja-mb}z_j$ with $z_j\in R_{mb}$. On each product of cosets the characters are precisely those with frequencies $w_j/p^{ja}\bmod p^{mb}$, up to constant phases. Dilation by the unit $\rho_0$ costs nothing. Thus \eqref{eq:dec} applies to the sums with each label $t\bmod p^b$ on these products of cosets. Combining the estimates by Minkowski in $L^{P_m/2}$ gives the same decoupling globally. Iterating over the $\lceil h/r\rceil$ blocks gives the stated estimate.
\end{proof}

Together with Theorem~\ref{thm:reduction} this proves both recursive
inequalities in Section~2 and completes the proof of \eqref{eq:cone}.

\end{document}